\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A criterion for discontinuous transitions in one-dimensional percolation, Ising and Potts models},pdfauthor={Yan Ru Pei},pdfkeywords={long-range percolation, random-cluster model, Ising model, Potts model, discontinuous phase transition, Thouless effect}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate]{itemsep=2pt,topsep=4pt}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\cF}{\mathcal F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cU}{\mathcal U}
\newcommand{\Cm}{C_-}
\newcommand{\Cp}{C_+}
\newcommand{\ind}{\mathbf 1}
\newcommand{\paperdoi}{10.5281/zenodo.25583536}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{A criterion for discontinuous transitions in one-dimensional percolation, Ising and Potts models}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}

\begin{document}
\maketitle

\begin{abstract}
Let \(J_d\ge0\) be summable couplings on \(\Z\), and let \(\Phi(N)\) be the total coupling between an interval of \(N\) points and one side of it. We show that in independent percolation, in the random-cluster model with \(q\ge1\), and in Ising and Potts chains, a transition, if there is one, is discontinuous whenever \(\Phi(N)/\log N\) does not tend to infinity. More precisely, if \(\Cm\) is the lower limit of this ratio and \(\theta>0\) is the probability that a point lies in an infinite cluster, then \(\Cm\theta^2\ge1\). This was known with the upper limit of \(d^2J_d\) in place of \(\Cm\), and for the Ising chain with the upper limit of \(\Phi(N)/\log N\). The proof adds up a known recursion between scales along a subsequence.
\end{abstract}

\section{Introduction}

\subsection{Results}

Let \(J=(J_d)_{d\ge1}\) with \(J_d\ge0\) and \(\sum_dJ_d<\infty\). In independent percolation on \(\Z\), each pair \(\{x,y\}\) is open with probability \(1-\exp(-J_{|x-y|})\). The random-cluster model with parameter \(q\ge1\) weights a configuration in addition by \(q\) to the number of its clusters, and \(q=1\) is independent percolation. Let \(\theta=\theta(J)\) be the probability that \(0\) lies in an infinite cluster, under the wired measure if \(q>1\); see Section~\ref{sec:rc}. Let
\begin{equation}\label{eq:phi}
 \Phi(N)=\sum_{d\ge1}\min(d,N)\,J_d,\qquad \Cm=\liminf_{N\to\infty}\frac{\Phi(N)}{\log N},\qquad \Cp=\limsup_{N\to\infty}\frac{\Phi(N)}{\log N}.
\end{equation}
The sum of \(J_{|x-y|}\) over the pairs with \(x\) in an interval of \(N\) points and \(y\) to the right of it is \(\Phi(N)\).

\begin{theorem}\label{thm:main}
Let \(q\ge1\). If \(\theta(J)>0\), then \(\Cm\,\theta(J)^2\ge1\).
\end{theorem}

In particular there is no infinite cluster if \(\Cm\le1\), since \(\theta<1\). For \(\lambda\ge0\) let \(\theta(\lambda)=\theta(\lambda J)\) and \(\lambda_c=\inf\{\lambda:\theta(\lambda)>0\}\).

\begin{corollary}\label{cor:jump}
Let \(q\ge1\), and suppose that \(\lambda_c<\infty\) and \(\Cm<\infty\). Then \(\Cm>0\) and \(\theta(\lambda_c)\ge(\lambda_c\Cm)^{-1/2}>0\). So \(\theta\) jumps at \(\lambda_c\).
\end{corollary}

Wang, Li, Chen and Yao \cite{WLCY} showed that \(\lambda_c<\infty\) if and only if \(\Cm>0\). We do not use this.

\begin{corollary}\label{cor:spins}
Let \(m(\beta)\) be the spontaneous magnetization at inverse temperature \(\beta\).
\begin{enumerate}[label=(\roman*)]
\item For the Ising chain with energy \(-\sum_{x<y}J_{y-x}\sigma_x\sigma_y\), either \(m(\beta)=0\) or \(2\beta\,\Cm\,m(\beta)^2\ge1\).
\item For the Potts chain with \(q\) states and energy \(-\sum_{x<y}J_{y-x}\ind\{\sigma_x=\sigma_y\}\), either \(m(\beta)=0\) or \(\beta\,\Cm\,m(\beta)^2\ge1\).
\end{enumerate}
If \(\Cm<\infty\) and there is an ordered phase at some \(\beta\), then \(m\) jumps at the critical point.
\end{corollary}

In (ii) \(m=(q\mu(\sigma_0=1)-1)/(q-1)\), where \(\mu\) is the state with boundary condition \(1\). The corollary follows from Theorem~\ref{thm:main} and Corollary~\ref{cor:jump} by the random-cluster representation \cite{Gr}: \(m=\theta(2\beta J)\) with \(q=2\) in (i), and \(m=\theta(\beta J)\) in (ii).

\subsection{Earlier work}

Thouless \cite{Th} predicted the jump for the Ising chain with \(J_d=d^{-2}\). If \(\limsup d^2J_d=B<\infty\), then \(\theta>0\) implies \(B\theta^2\ge1\). This is due to Aizenman and Newman \cite{AN} for percolation and to Aizenman, Chayes, Chayes and Newman \cite{ACCN} for \(q\ge1\) (stated there when \(d^2J_d\) converges). Duminil-Copin, Garban and Tassion \cite{DGT} gave a short proof for \(J_d=\beta d^{-2}\), \(d\ge2\), with any \(J_1\) and \(q\ge1\), by a recursion between the scales \(n\) and \(Cn\).

Wang, Li, Chen and Yao \cite{WLCY} replaced the pointwise bound by one on \(\Phi\). They proved that the Ising chain has \(m=0\) or \(2\beta\,\Cp\,m^2\ge1\). For this they wrote the recursion for general \(J\), and observed that its costs, averaged over all scales, add up to \(\Phi\). They asked what happens if \(\Cm>0\) and \(\Cp=\infty\). Corollary~\ref{cor:spins}(i) says that the magnetization still jumps if \(\Cm\) is finite.

So the recursion in Section~\ref{sec:rec} is known, and we include the proof to make the paper self-contained. In fact Theorem~\ref{thm:main} needs only a small change in the averaging argument of \cite{WLCY} (Section~X, that is ten, of the supplement): integrate there up to \(x/\lambda\) instead of \(x\), where \(\lambda\) is the ratio of the two scales in the recursion, and let \(x\) run through a sequence with \(\Phi(x)\le C'\log x\), where \(C'>\Cm\). The argument is written for \(q=2\), but its inputs hold for all \(q\ge1\). We give a discrete version.

What we add is that a bound on \(\Phi\) along a single sequence of scales is enough, although \(\Phi\) may grow very unevenly in between, and that the result holds for all \(q\ge1\). The proof is short. The recursion loses a factor at scales with many long edges, and it does not gain when the probability in question is already of order one. We follow the logarithm of this probability like the waiting time in a queue. If \(\Cm\theta^2<1\), the load up to a scale \(N\) with small \(\Phi(N)\) is below capacity. So the queue is empty at a positive proportion of the scales, and at some of these there are also few long edges. This gives the contradiction. We have not found Theorem~\ref{thm:main} in the literature.

\subsection{An example, and the converse}

\begin{remark}[\(\Cm<\infty=\Cp\)]\label{rem:ex}
Let \(D_i=2^{i!}\), \(c_i=i\log D_i\), and \(J_n=n^{-2}\) for all \(n\), except that \(J_{D_i}=D_i^{-2}+c_i/D_i\) for \(i\ge1\). Since \(\sum_{j\le i}j\cdot j!=(i+1)!-1\), we have \(\sum_{j\le i}c_j=\log D_{i+1}-\log2\). So at \(N=\lfloor D_{i+1}/c_{i+1}\rfloor\) the terms \(c_j/D_j\) contribute at most \(\log D_{i+1}+O(1)=(1+o(1))\log N\) to \(\Phi(N)\). For \(D_i\le N<D_{i+1}\) they contribute at least \(\sum_{j\le i}c_j=\log D_{i+1}-\log2\ge\log N-\log2\). The terms \(n^{-2}\) contribute \(\log N+O(1)\). Hence \(\Cm=2\). But \(\Phi(D_i)\ge c_i=i\log D_i\), so \(\Cp=\infty\). There is a transition, by \cite{NS} for \(q=1\) and by comparison \cite[Theorem~4.2]{ACCN} for \(q>1\), and by Corollary~\ref{cor:jump} it is discontinuous.
\end{remark}

By Corollary~\ref{cor:jump}, a transition can only be continuous if \(\Phi(N)/\log N\to\infty\). For percolation and for the Ising chain we do not know whether this condition is also sufficient. Bäumler and Hutchcroft \cite[pp.~3 and~5]{BH} conjectured continuity for percolation if \(d^2J_d\to\infty\), which is a stronger condition. Continuity is known for percolation \cite{Be,Hu} and for the Ising chain \cite{ADS} under further conditions on \(J\). The author's preprints \cite{P3,PI} treat kernels closer to the inverse square. The kernel \(J_d=(j+1)2^{-j}\) for \(d=2^j\), \(j\ge0\), and \(J_d=0\) for other \(d\), has \(\Phi(N)\) of order \((\log N)^2\). So Theorem~\ref{thm:main} says nothing about its critical point, and we do not know of a result that applies to it. For Potts chains with \(q\ge3\) and \(J_d=d^{-s}\), where \(s>1\) is close to \(1\), the magnetization jumps at some temperature for a different reason \cite[Theorem~3.4 and Lemma~4.12]{BCC}. As far as we know it is open whether this is the critical point; see \cite[Section~3.5]{BCC}.

\section{Random-cluster measures}\label{sec:rc}

For finite \(S\subset\Z\) let \(E(S)\) be the set of pairs with at least one endpoint in \(S\), and let \(F\subset E(S)\). We write \(\Pp_{S,F}\) for the probability measure on \(\{0,1\}^F\) that has density proportional to \(q^{k(\omega)}\) with respect to the product measure in which a pair at distance \(d\) is open with probability \(p_d=1-e^{-J_d}\). Here \(k(\omega)\) is the number of clusters when all points outside \(S\) are identified. Since \(1\le q^k\le q^{|S|+1}\), this is well defined for infinite \(F\) as well. Let \(\Pp_S=\Pp_{S,E(S)}\). We call pairs edges. The following facts are standard for \(q\ge1\) \cite{Gr}. They hold for all measures \(\Pp_{S,F}\).
\begin{enumerate}[label=(F\arabic*)]
\item Increasing events are positively correlated.
\item Given all other edges, an edge of length \(d\) is open with probability at most \(p_d\). Moreover \(\Pp(e\text{ open},A)\le(e^{J_d}-1)\,\Pp(e\text{ closed},A)\) for every event \(A\) that does not depend on \(e\). By (F1), all edges of a set are closed with probability at least \(\exp(-\sum J)\), where the sum is over the set.
\item Let \(F\subset F'\subset E(S)\). Then \(\Pp_{S,F}\) is stochastically dominated by the restriction of \(\Pp_{S,F'}\) to \(F\). Given the edges outside \(F\), on the event that no edge of \(E(S)\setminus F\) is open, the law of the edges in \(F\) is dominated by \(\Pp_{S,F}\). Here the edges outside \(F\) may belong to a larger measure \(\Pp_{S',F'}\) with \(S\subset S'\) and \(F\subset F'\). The first statement holds because \(\Pp_{S,F}\) is \(\Pp_{S,F'}\) conditioned on a decreasing event. The second holds because the number of clusters under any identification of the points outside \(S\) into finitely many classes, minus \(k(\omega)\), is a decreasing function of \(\omega\).
\end{enumerate}

For infinite \(F\) let \(F_M\) be the set of the pairs in \(F\) with both points in \([-M,M]\). Under the product measure almost surely only finitely many edges of \(F\) are open, so \(q^{k(\omega\cap F_M)}\to q^{k(\omega)}\) boundedly as \(M\to\infty\), and the facts pass from finite to infinite \(F\).

Let \(\Lambda_R=[-R,R]\cap\Z\) and \(\theta_R=\Pp_{\Lambda_R}(0\text{ is joined to }\Z\setminus \Lambda_R)\). By (F3) \(\theta_R\) is nonincreasing in \(R\). The measures \(\Pp_{\Lambda_R}\) decrease to a translation invariant measure \(\Pp\), the wired measure on \(\Z\), and
\[
 \theta=\lim_{R\to\infty}\theta_R=\Pp(0\text{ lies in an infinite cluster}).
\]
For the last equality let \(r<R\). We have \(\Pp(0\leftrightarrow\Z\setminus \Lambda_r)\le\theta_r\) and \(\theta_R\le\Pp_{\Lambda_R}(0\leftrightarrow\Z\setminus \Lambda_r)\). By (F2) some edge from \(\Lambda_r\) to \(\Z\setminus \Lambda_M\) is open with probability at most \(2(2r+1)\sum_{d>M-r}J_d\) under every \(\Pp_{\Lambda_R}\). So the event \(\{0\leftrightarrow\Z\setminus \Lambda_r\}\) is approximated by local events uniformly in \(R\), and its probability under \(\Pp_{\Lambda_R}\) tends to that under \(\Pp\) as \(R\to\infty\). Then let \(r\to\infty\).

The measure \(\Pp\) is mixing. Indeed, let \(A,B\) be increasing events that depend on edges inside \(\Lambda_r\), and let \(\tau_xB\) be the translate of \(B\). If \(R>r\) and \(|x|>R+r\), then \(\tau_xB\) does not depend on the edges in \(E(\Lambda_R)\). By (F3), applied under \(\Pp_{\Lambda_M}\) with \(M\to\infty\), \(\Pp(A\cap\tau_xB)\le\Pp_{\Lambda_R}(A)\,\Pp(B)\), and by (F1) \(\Pp(A\cap\tau_xB)\ge\Pp(A)\,\Pp(B)\). Let \(x\to\infty\) and then \(R\to\infty\). The indicators of the events that all edges of a finite set are open span the local functions, so this suffices.

Let \(T(n)=\sum_{d>n}J_d\). If \(n\) is even then \(\min(d,n)-\min(d,n/2)=n/2\) for \(d\ge n\), so
\begin{equation}\label{eq:tail}
 n\,T(n)\le2\bigl(\Phi(n)-\Phi(n/2)\bigr).
\end{equation}

\section{The recursion}\label{sec:rec}

For \(n\ge1\) and \(i\in\Z\) let \(B_i(n)=[3n(i-1),3n(i+1))\cap\Z\). We say that \(B_i(n)\) is \emph{\(n\)-crossed} if there is a path of open edges of length at most \(n\) from a point to the left of \(B_i(n)\) to a point to the right of it, with all intermediate points in \(B_i(n)\). This depends on the edges of length at most \(n\) that touch \(B_i(n)\). Let \(F_n\) be the set of these edges for \(i=0\), let \(\Q_n=\Pp_{B_0(n),F_n}\), and
\[
 p(n)=1-\Q_n\bigl(B_0(n)\text{ is }n\text{-crossed}\bigr).
\]
By (F2) \(p(n)>0\). By (F3) the following holds for every measure \(\Pp_{S',F'}\) such that \(B_i(n)\subset S'\) and \(F'\) contains all pairs of length at most \(n\) that touch \(B_i(n)\).
\begin{equation}\label{eq:cond}
\begin{minipage}{0.86\textwidth}
Given all edges except those of length at most \(n\) that touch \(B_i(n)\), and on the event that no longer edge that touches \(B_i(n)\) is open, the block \(B_i(n)\) is \(n\)-crossed with conditional probability at most \(1-p(n)\).
\end{minipage}
\end{equation}

\begin{proposition}\label{prop:rec}
Let \(\rho>\theta\) and \(\eps>0\). There is \(n_0\) such that for all integers \(C\ge15\) and all even \(n\ge n_0\)
\begin{equation}\label{eq:rec}
 p(Cn)\ \ge\ \frac C{15}\,\min\Bigl\{p(n),\frac1C\Bigr\}\,\exp\Bigl(-(1+\eps)\rho^2\bigl(\Phi(Cn)-\Phi(n)\bigr)-40\bigl(\Phi(n)-\Phi(n/2)\bigr)\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
Fix \(R\) with \(\theta_R<\rho\), and let \(n>2R\). We work under \(\Q_{Cn}\), where all edges have length at most \(Cn\) and touch \([-3Cn,3Cn)\). An edge is \emph{short} if its length is at most \(n\), and otherwise \emph{long}. A long open edge \(\{x,y\}\) is a \emph{bridge} if, in the configuration without \(\{x,y\}\), \(x\) is joined to a point outside \(x+\Lambda_R\) and \(y\) to a point outside \(y+\Lambda_R\). The block \(B_i(n)\) is \emph{bridged} if
\begin{enumerate}[label=(\arabic*)]
\item some bridge \(\{x,y\}\) has \(x<3n(i-1)\) and \(y\ge3n(i+1)\), or
\item some long open edge has an endpoint in \([3ni-5n,3ni+5n)\).
\end{enumerate}
Let \(\cU\) be the set of the blocks \(B_i(n)\subset[-Cn,Cn)\) with \(i\) divisible by \(3\) that are not bridged.

\emph{Step 1: if \(B_0(Cn)\) is \(Cn\)-crossed, then every block in \(\cU\) is \(n\)-crossed.} Take a simple open path from \(x'<-3Cn\) to \(y'\ge3Cn\) with intermediate points in \(B_0(Cn)\), and \(B_i(n)\in\cU\). Suppose that the path has an edge \(\{x,y\}\) with \(x<3n(i-1)\) and \(y\ge3n(i+1)\). It is long. Since \(B_i(n)\subset[-Cn,Cn)\) and \(|x-y|\le Cn\), we have \(x\ge-2Cn\) and \(y\le2Cn\). The rest of the path joins \(x\) and \(y\), in some order, to \(x'\) and \(y'\). All four distances are at least \(Cn>R\). So \(\{x,y\}\) is a bridge, against (1). Hence no edge of the path jumps over \(B_i(n)\), and the path contains a passage from the left of \(B_i(n)\) to the right with intermediate points in \(B_i(n)\). All edges of this passage touch \(B_i(n)\). By (2) they are short.

\emph{Step 2: conditioning.} Let \(\cF\) be generated by all long edges, and by all short edges that have an endpoint within distance \(R\) of an endpoint of an open long edge. All sets of edges here are finite. The set \(\cU\) is \(\cF\)-measurable. Let \(B_i(n)\in\cU\). By (2) no open long edge touches \(B_i(n)\), and every endpoint \(z\) of an open long edge lies outside \([3ni-5n,3ni+5n)\). A revealed short edge has both endpoints within distance \(R+n\le2n\) of such a \(z\), so it does not touch \(B_i(n)=[3ni-3n,3ni+3n)\). Two blocks in \(\cU\) have distance larger than \(n\), so no short edge touches both. By \eqref{eq:cond}, applied to the blocks in \(\cU\) one after the other, the conditional probability given \(\cF\) that all of them are \(n\)-crossed is at most \((1-p(n))^{|\cU|}\). Let \(t=\min\{p(n),1/C\}\). Since \(|\cU|\le C\), we have \(t|\cU|\le1\) and
\[
 (1-p(n))^{|\cU|}\le e^{-t|\cU|}\le1-(1-e^{-1})\,t\,|\cU|.
\]
With Step 1 we get \(p(Cn)\ge(1-e^{-1})\,t\,\E|\cU|\).

\emph{Step 3: the probability of a bridge.} Let \(\{x,y\}\) have length \(d\in(n,Cn]\), with \(x,y\in[-2Cn,2Cn]\). Let \(G\) be the event that, in the configuration without \(\{x,y\}\), both \(x\) and \(y\) are joined to the outside of \(x+\Lambda_R\) and \(y+\Lambda_R\). By (F2) \(\{x,y\}\) is a bridge with probability at most \((e^{J_d}-1)\,\Q_{Cn}(G,\{x,y\}\text{ closed})\). Let \(W\) be the set of pairs with one endpoint in \(x+\Lambda_R\) and the other in \(y+\Lambda_R\). Suppose that \(\{x,y\}\) is closed and \(G\) occurs. Then either another pair in \(W\) is open, which has probability at most \((2R+1)^2\sup_{d'\ge n-2R}J_{d'}\). Or all pairs in \(W\) are closed, and the events \(G_x\) and \(G_y\) occur, where \(G_x\) is the event that \(x\) is joined to the outside of \(x+\Lambda_R\) by edges that touch \(x+\Lambda_R\) and are not in \(W\). Given all edges except these, and on the event that all pairs in \(W\) are closed, \(G_x\) has conditional probability at most \(\theta_R\), by (F3) used twice. The event \(G_y\) does not depend on these edges. So the second case has probability at most \(\theta_R^2\). Since \(\theta_R<\rho\) and \(J_d\to0\), \(\{x,y\}\) is a bridge with probability at most \(\rho^2J_d\) if \(n\ge n_0\), where \(n_0\) does not depend on \(C\).

\emph{Step 4: the number of unbridged blocks.} The events that \(\{x,y\}\) is not a bridge, and that it is closed, are decreasing. For (1) there are \(d-6n\) pairs of length \(d>6n\), and all have \(x,y\in[-2Cn,2Cn]\). For (2) there are at most \(20n\) pairs of each length \(d>n\). Increase \(n_0\) so that \(1-u\ge e^{-(1+\eps)u}\) for \(0\le u\le\rho^2\sup_{d\ge n_0}J_d\). By (F1), (F2) and Step 3
\[
 \Q_{Cn}\bigl(B_i(n)\text{ is not bridged}\bigr)\ge\exp\Bigl(-(1+\eps)\rho^2\sum_{6n<d\le Cn}(d-6n)J_d-20\,n\,T(n)\Bigr).
\]
The sum is at most \(\sum_d(\min(d,Cn)-\min(d,n))J_d=\Phi(Cn)-\Phi(n)\), and \(20nT(n)\le40(\Phi(n)-\Phi(n/2))\) by \eqref{eq:tail}. The number of \(i\) divisible by \(3\) with \(B_i(n)\subset[-Cn,Cn)\) is at least \(\frac{2C}9-\frac53\ge\frac C9\) for \(C\ge15\). Since \((1-e^{-1})/9>1/15\), the claim follows.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}

Suppose that \(\theta>0\) and \(\Cm\theta^2<1\). Choose \(C'>\Cm\), \(\rho>\theta\) and \(\eps>0\) with \(\kappa:=(1+\eps)\rho^2C'<1\), and let \(\delta=1-\kappa\). Let \(n_0\) be as in Proposition~\ref{prop:rec}. Let \(L\ge4\) be an integer with \((40C'+4)/L\le\delta/4\), and let \(C=2^L\). We write \(\varphi_j=\Phi(2^j)\).

\emph{Choice of the scales.} There are infinitely many \(m\) with \(\varphi_m\le C'(m+1)\log2\): take \(N\) with \(\Phi(N)\le C'\log N\) and \(m=\lfloor\log_2N\rfloor\). Fix \(j_0\ge1\) with \(2^{j_0}\ge n_0\). Since \(\sum_{j_0\le j\le m}(\varphi_j-\varphi_{j-1})\le\varphi_m\), for each \(m\) there is a residue class \(s\in\{0,\dots,L-1\}\) modulo \(L\) with
\begin{equation}\label{eq:class}
 \sum_{\substack{j_0\le j\le m\\ j\equiv s}}(\varphi_j-\varphi_{j-1})\le\frac{\varphi_m}L.
\end{equation}
Fix an \(s\) that occurs for infinitely many of these \(m\), and from now on consider only these \(m\). Let \(j_k=s+kL\) and \(n_k=2^{j_k}\), let \(k_0\) be the smallest \(k\) with \(j_k\ge j_0\), and let \(K=K(m)\) be the largest \(k\) with \(j_k\le m\). Then \(m<(K+2)L\), so
\begin{equation}\label{eq:phim}
 \varphi_m\le C'(K+3)L\log2.
\end{equation}

\emph{The queue.} Let \(b=\log C=L\log2\) and \(X_k=\max\{0,-\log p(n_k)-b\}\) for \(k\ge k_0\). Then \(X_k<\infty\) and \(\min\{p(n_k),1/C\}=e^{-b-X_k}\). By Proposition~\ref{prop:rec} with \(n=n_k\) we have \(-\log p(n_{k+1})\le X_k+v_k\), where
\[
 v_k=\log15+(1+\eps)\rho^2(\varphi_{j_{k+1}}-\varphi_{j_k})+40(\varphi_{j_k}-\varphi_{j_k-1})\ge0.
\]
So \(X_{k+1}\le\max\{0,X_k+v_k-b\}\). This is the recursion for the waiting time in a queue in which work \(v_k\) arrives and work \(b\) can be done in each step. In all cases \(X_{k+1}-X_k\le v_k-b+b\,\ind\{X_{k+1}=0\}\). Let \(Z\) be the number of \(k\in(k_0,K]\) with \(X_k=0\). Summing over \(k_0\le k<K\) we get
\[
 Z\ge(K-k_0)-\frac1b\Bigl(X_{k_0}+\sum_{k_0\le k<K}v_k\Bigr).
\]
By \eqref{eq:class}, \eqref{eq:phim} and \(\log15<4\log2\),
\[
 \sum_{k_0\le k<K}v_k\le K\log15+(1+\eps)\rho^2\varphi_m+\frac{40\,\varphi_m}L\le b\Bigl(\kappa+\frac{40C'+4}L\Bigr)(K+3)\le b\Bigl(1-\frac{3\delta}4\Bigr)(K+3).
\]
So \(Z\ge\frac{3\delta}4K-O(1)\), where \(O(1)\) does not depend on \(m\).

\emph{Good scales.} By \eqref{eq:tail}, \eqref{eq:class} and \eqref{eq:phim} we have \(\sum_{k_0\le k\le K}n_kT(n_k)\le2\varphi_m/L\le2C'(K+3)\). Let \(A=8C'/\delta\). Then \(n_kT(n_k)>A\) for at most \(\frac\delta4(K+3)\) of these \(k\). So at least \(\frac\delta2K-O(1)\) of the \(k\le K\) satisfy both
\[
 p(n_k)\ge\frac1C\qquad\text{and}\qquad n_kT(n_k)\le A.
\]
Since \(K(m)\) is unbounded, there are infinitely many such scales.

\emph{Conclusion.} Let \(n\) be one of these scales. Let \(\cA_n\) be the event that some point of \([-3n,3n)\) is joined to a point outside \([-9n,9n)\), and \(\cB_n\) the event that all edges longer than \(n\) that touch \([-9n,9n)\) are closed. Let \(M\) be large. By (F2) \(\Pp_{\Lambda_M}(\cB_n)\ge\exp(-36nT(n))\ge e^{-36A}\). The blocks \(B_{-2}(n)=[-9n,-3n)\) and \(B_2(n)=[3n,9n)\) have distance larger than \(n\). By \eqref{eq:cond}, applied twice, with \(\Pp_{\Lambda_M}\)-probability at least \(p(n)^2e^{-36A}\ge C^{-2}e^{-36A}\) the event \(\cB_n\) occurs and neither of the two blocks is \(n\)-crossed. This event is decreasing, so the bound holds for \(\Pp\) as well. On this event \(\cA_n\) does not occur. Indeed, a path from \([-3n,3n)\) to its first point outside \([-9n,9n)\) would use only edges of length at most \(n\), and would contain a passage over one of the two blocks. Hence
\[
 \Pp(\cA_n)\le1-C^{-2}e^{-36A}\qquad\text{for infinitely many }n.
\]
But \(\cA_n\) occurs if some point of \([-3n,3n)\) lies in an infinite cluster. Since \(\Pp\) is ergodic and \(\theta>0\), the probability of this tends to \(1\) as \(n\to\infty\). This is a contradiction. \qed

\begin{proof}[Proof of Corollary~\ref{cor:jump}]
\(\Phi\) and \(\Cm\) are linear in \(J\), and \(\theta(\lambda)\) is nondecreasing. For \(\lambda>\lambda_c\) Theorem~\ref{thm:main} gives \(\lambda\Cm\theta(\lambda)^2\ge1\). So \(\Cm>0\), and \(\lambda_c\ge1/\Cm>0\) since \(\theta\le1\). For fixed \(R\) the probability \(\theta_R(\lambda)\) is continuous in \(\lambda\). It is the limit, uniformly for bounded \(\lambda\), of the same probability with all edges that leave \(\Lambda_M\) closed, as \(M\to\infty\), since \(q^{k(\omega)}\) is bounded and the edges from \(\Lambda_R\) to \(\Z\setminus \Lambda_M\) have total weight at most \(2(2R+1)\lambda\sum_{d>M-R}J_d\). Moreover \(\theta(\lambda)\le\theta_R(\lambda)\). Letting \(\lambda\downarrow\lambda_c\) we get \((\lambda_c\Cm)^{-1/2}\le\theta_R(\lambda_c)\) for every \(R\). Let \(R\to\infty\).
\end{proof}

\section{Remarks}

\begin{remark}[A series]\label{rem:series}
We have
\[
 \frac1\Cm=\inf\Bigl\{s>0:\sum_{N\ge1}e^{-s\Phi(N)}<\infty\Bigr\},
\]
with \(1/0=\infty\), \(1/\infty=0\) and \(\inf\emptyset=\infty\). If \(s\Cm>1\) the terms are at most \(N^{-a}\) for some \(a>1\) and all large \(N\). If \(s\Cm<1\) then \(Ne^{-s\Phi(N)}\) is unbounded, and the series diverges because its terms are nonincreasing. So Theorem~\ref{thm:main} says that \(\theta>0\) implies \(\sum_Ne^{-s\Phi(N)}<\infty\) for every \(s>\theta^2\). For \(s=\theta^2\) this can fail, by the next remark. The series has a meaning for random covering, in a discrete analogue of the setting of Shepp \cite{Sh}. For \(x\ge1\) and \(d\ge1\) place the interval \(\{x,\dots,x+d-1\}\) with probability \(1-e^{-sJ_d}\), independently. The point \(N\) is uncovered with probability \(e^{-s\Phi(N)}\). The uncovered points, with \(0\) counted as uncovered, form a renewal process, so infinitely many points are uncovered if and only if the series diverges. Heuristically, the bridges in Section~\ref{sec:rec} play the role of the intervals with \(s=\theta^2\), and an uncovered point is a place where the cluster of \(0\) can be cut.
\end{remark}

\begin{remark}[Sharpness]\label{rem:sharp}
The constant \(1\) in Theorem~\ref{thm:main} is best possible for every \(q\ge1\). Indeed, for every \(B>1\) the kernel with \(J_d=B/d^2\) for \(d\ge2\) and \(J_1\) large enough has \(\theta>0\) \cite[Theorem~4(i)]{DGT}, and \(\Cm\theta^2\le\Cm=B\), and \(B\) can be taken arbitrarily close to \(1\). At \(\lambda_c\) more is known. If \(d^2J_d\to B\in(0,\infty)\) then \(\Cm=B\). In this case Imbrie and Newman \cite{IN} conjectured that \(\lambda_cB\,\theta(\lambda_c)^2=1\) for percolation. This equality, and \(2\beta_cB\,m(\beta_c)^2=1\) for the Ising chain, are proved in two recent preprints, \cite{P2} by the author and \cite{Bh}. So for percolation with the kernel \(\lambda_cB/d^2\) the terms of the series in Remark~\ref{rem:series} with \(s=\theta^2\) are of order \(1/N\), and the series diverges. In general equality fails at \(\lambda_c\). As noted in \cite{WLCY}, if the couplings are moved from \(d\) to \(rd\) with an integer \(r\ge2\), then \(\Z\) splits into \(r\) copies of the old model. This does not change \(\theta\), but it multiplies \(\Cm\) by \(r\).
\end{remark}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.


\begin{thebibliography}{99}\small
\bibitem{ACCN} M. Aizenman, J. T. Chayes, L. Chayes and C. M. Newman. \emph{Discontinuity of the magnetization in one-dimensional \(1/|x-y|^2\) Ising and Potts models}. Journal of Statistical Physics \textbf{50} (1988), 1--40. \href{https://doi.org/10.1007/BF01022985}{doi:10.1007/BF01022985}.
\bibitem{ADS} M. Aizenman, H. Duminil-Copin and V. Sidoravicius. \emph{Random currents and continuity of Ising model's spontaneous magnetization}. Communications in Mathematical Physics \textbf{334} (2015), 719--742. \href{https://doi.org/10.1007/s00220-014-2093-y}{doi:10.1007/s00220-014-2093-y}.
\bibitem{AN} M. Aizenman and C. M. Newman. \emph{Discontinuity of the percolation density in one dimensional \(1/|x-y|^2\) percolation models}. Communications in Mathematical Physics \textbf{107} (1986), 611--647. \href{https://doi.org/10.1007/BF01205489}{doi:10.1007/BF01205489}.
\bibitem{BH} J. Bäumler and T. Hutchcroft. \emph{A discontinuous percolation phase transition on the hierarchical lattice}. Preprint (2025). \href{https://arxiv.org/abs/2512.12124v1}{arXiv:2512.12124v1}.
\bibitem{Be} N. Berger. \emph{Transience, recurrence and critical behavior for long-range percolation}. Communications in Mathematical Physics \textbf{226} (2002), 531--558. \href{https://doi.org/10.1007/s002200200617}{doi:10.1007/s002200200617}.
\bibitem{Bh} D. Bhattacharya. \emph{Universal Critical Jump for Inverse-Square Ising Ferromagnets}. Preprint (2026). \href{https://arxiv.org/abs/2610.36131v1}{arXiv:2610.36131v1}.
\bibitem{BCC} M. Biskup, L. Chayes and N. Crawford. \emph{Mean-field driven first-order phase transitions in systems with long-range interactions}. Journal of Statistical Physics \textbf{122} (2006), 1139--1193. \href{https://doi.org/10.1007/s10955-005-8072-0}{doi:10.1007/s10955-005-8072-0}. Theorem numbers refer to \href{https://arxiv.org/abs/math-ph/0501067v2}{arXiv:math-ph/0501067v2}.
\bibitem{DGT} H. Duminil-Copin, C. Garban and V. Tassion. \emph{Long-range models in 1D revisited}. Annales de l'Institut Henri Poincaré, Probabilités et Statistiques \textbf{60} (2024), 232--241. \href{https://doi.org/10.1214/22-AIHP1355}{doi:10.1214/22-AIHP1355}.
\bibitem{Gr} G. Grimmett. \emph{The Random-Cluster Model}. Grundlehren der mathematischen Wissenschaften \textbf{333}, Springer, 2006. \href{https://doi.org/10.1007/978-3-540-32891-9}{doi:10.1007/978-3-540-32891-9}.
\bibitem{Hu} T. Hutchcroft. \emph{Power-law bounds for critical long-range percolation below the upper-critical dimension}. Probability Theory and Related Fields \textbf{181} (2021), 533--570. \href{https://doi.org/10.1007/s00440-021-01043-7}{doi:10.1007/s00440-021-01043-7}.
\bibitem{IN} J. Z. Imbrie and C. M. Newman. \emph{An intermediate phase with slow decay of correlations in one dimensional \(1/|x-y|^2\) percolation, Ising and Potts models}. Communications in Mathematical Physics \textbf{118} (1988), 303--336. \href{https://doi.org/10.1007/BF01218582}{doi:10.1007/BF01218582}.
\bibitem{NS} C. M. Newman and L. S. Schulman. \emph{One dimensional \(1/|j-i|^s\) percolation models: The existence of a transition for \(s\le2\)}. Communications in Mathematical Physics \textbf{104} (1986), 547--571. \href{https://doi.org/10.1007/BF01211064}{doi:10.1007/BF01211064}.
\bibitem{P2} Y. R. Pei. \emph{The critical density in one-dimensional inverse-square percolation}. Preprint (2026). \href{https://doi.org/10.5281/zenodo.25536532}{doi:10.5281/zenodo.25536532}.
\bibitem{P3} Y. R. Pei. \emph{Continuity at the threshold for one-dimensional percolation heavier than the inverse square}. Preprint, version 2 (2026). \href{https://doi.org/10.5281/zenodo.25557743}{doi:10.5281/zenodo.25557743}.
\bibitem{PI} Y. R. Pei. \emph{Continuity of the magnetization in Ising chains heavier than the inverse square}. Preprint (2026). \href{https://doi.org/10.5281/zenodo.25566658}{doi:10.5281/zenodo.25566658}.
\bibitem{Sh} L. A. Shepp. \emph{Covering the line with random intervals}. Zeitschrift f\"ur Wahrscheinlichkeitstheorie und Verwandte Gebiete \textbf{23} (1972), 163--170. \href{https://doi.org/10.1007/BF00536556}{doi:10.1007/BF00536556}.
\bibitem{Th} D. J. Thouless. \emph{Long-range order in one-dimensional Ising systems}. Physical Review \textbf{187} (1969), 732--733. \href{https://doi.org/10.1103/PhysRev.187.732}{doi:10.1103/PhysRev.187.732}.
\bibitem{WLCY} Q. Wang, Z. Li, K. Chen and Z. Yao. \emph{Onset of ferromagnetic order in Ising chains}. Preprint (2026). \href{https://arxiv.org/abs/2611.41391v1}{arXiv:2611.41391v1}.
\end{thebibliography}
\end{document}